\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,longtable,microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Identifying Hadamard matrices from partial and damaged data},
 pdfauthor={Patrick Farrell}}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\Hn}{\mathcal H_n}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F_2}
\newcommand{\umin}{U_{\min}}
\newcommand{\hexag}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\leancommit}{f5d9634084ce767976500efdcf063629171c38c8}
\newcommand{\projecturl}{https://github.com/paf0186/math/tree/\leancommit/hadamard/repair-library}
\newcommand{\proofurl}{https://github.com/paf0186/math/blob/\leancommit/hadamard/repair-library}
\title[Identifying Hadamard matrices]{Identifying Hadamard matrices\\
from partial and damaged data}
\author{Patrick Farrell}
\email{patrick@mulberrytree.us}
\date{}
\begin{document}
\begin{abstract}
We give bounds for determining and recovering real Hadamard matrices
from partial or damaged data. At powers of two one mask hides
$\Theta(n^2/\log^2 n)$ cells while separating all targets.
A sign square with a linear error budget has a quasipolynomial
repair list. Fresh observations resolve the list with failure probability
at most $n^{-2}$ at a matching worst case scale when the flip probability
is bounded away from zero. Bounded row product support permits polynomial
recovery from a vanishing fraction of entries. Delete independent
uniform sets of $r$ rows and $c$ columns with $r,c=O(n^{1/4})$.
The completion classes modulo signed permutations of lost lines are
usually indexed by independent sets in a graph on lost closed
quadruples. These results complement
Kline's determination theorem
\cite[Theorem~1.1]{K} and his constant-rate decoders
\cite[Theorems~1 and~2]{Kd}. Farrell's minimum
trades control separation \cite[Section~3]{Ftr}. His near-miss
threshold gives a repair guarantee under a Gram error bound
\cite[Theorem~1.1]{N}. The appendix identifies the Lean declarations.
\end{abstract}
\maketitle

\section{Introduction}

We study when partial or damaged data determine a Hadamard matrix and
how to find the compatible matrices. A real Hadamard matrix is an
$n\times n$ sign matrix $H$ with $HH\tr=nI$, where $n>0$.
Write $\Hn$ for the set of such matrices, with labels in
$[n]=\{0,\ldots,n-1\}$. Let $d(X,Y)$ count unequal entries. We retain
labels and signs throughout, except for the specified operations
within the missing lines in Section~\ref{sec:lines}. Logs are natural
unless the base is shown.

For a fixed observation set that must separate all targets, the
largest number of hidden cells has order $n^2/\log^2 n$ at powers
of two. A mask of this size can retain at least $(1-\epsilon)n$
of the distance between every distinct pair, for any fixed
$0<\epsilon<1$. The lower bound on the hidden area holds at all
orders. The upper bound depends on the factors of the order.

For a sign square $X$ and a fixed $C\ge1$, we list all Hadamard
matrices at distance at most $Cn$ in quasipolynomial time. Suppose
the target is in this list. Fresh observations with retention
probability $p$ and conditional flip probability $(1-\rho)/2$
identify it with failure probability at most $n^{-2}$ when
$np\rho^2$ is at least a constant times $\log^2 n$.
This scale is necessary in the worst case along powers of two for
$\rho$ bounded away from one. For clean observations we give a
threshold for the ambiguity caused by a family of Walsh trades.

With no damaged copy, a polynomial decoder learns the coefficients
of products of three rows from the observed signs. If each distinct
triple has at most $s$ main coefficients and the sum of absolute
values outside them is at most $1/16$, recovery succeeds with
probability at least $1-3/n^2$ when $np^4\rho^8\ge65536s^2\log n$.
For whole-line loss, delete independent uniform sets of $r$ rows
and $c$ columns and keep their common surviving rectangle. At
$r,c=O(n^{1/4})$, the completion classes correspond, with probability
tending to one, to independent sets in the graph on lost closed
quadruples. We give the graph law for Walsh matrices.

Kline \cite[Theorem~1.1]{K} shows that $O(n^2/\log n)$ uniformly
chosen visible entries determine a target fixed before the draw
with high probability. His Corollary~1.10 gets the same query count
by choosing the cells adaptively. At a Hadamard order $n\ge2$,
his Proposition~1.3 requires more than $n^2/4$ fixed visible cells
to distinguish every target. At powers of two our bound for that
last question requires $n^2-O(n^2/\log^2 n)$ visible cells.
Kline \cite[Theorems~1 and~2]{Kd} gives randomized polynomial-time
algorithms for arbitrary fixed targets with $57.5\%$ erasures
or $14.257\%$ sign flips in separate models. The probability
of error tends to zero in both. Here the sparse row product
condition allows both kinds of damage in a single observation law
and can permit vanishing observation density.

The trade bound of \'O Cath\'ain and Wanless \cite[Theorem~4]{OW}
gives $d(H,Y)\ge n$ for distinct $H,Y\in\Hn$. Farrell
\cite[Theorem~1 and Section~3]{Ftr} describes the minimum trades
when $n\equiv4\pmod8$, and gives the block structure used below at
all orders. His results on prescribed erasures count labelled
completions of the same visible data \cite[Section~6]{Ftr}.
For sign squares with Gram error $\|XX\tr-nI\|_F^2$ strictly between
zero and $16n$, at orders $4\mid n$ with $n\ge12$, the near-miss
threshold gives a unique Hadamard matrix within two edits. At orders
$n=4q$ with a skew Hadamard factor of order $q$, the matching
construction at error $16n$ has minimum distance $n$, attained
by a specified repair \cite[Theorems~1.1 and~1.3]{N}.
Our damaged-copy results use
a Hamming radius as input. They concern the recovery side of repair:
the possible targets and how the given data constrain them.

\section{Fixed observation masks}\label{sec:masks}

A mask $M$ specifies the hidden cells. A trade is the support of
$H-Y$ for distinct $H,Y\in\Hn$. Thus the entries outside $M$
distinguish every pair exactly when $M$ contains no trade. Call
such a mask safe, and let $U(n)$ be its maximum size.
Let $\umin(n)$ be the maximum size when only trades of size $n$
are excluded. At an order admitting no matrix both maxima are
$n^2$. At a Hadamard order a line negation attains the lower bound
$n$ on trade size.

\begin{theorem}[Lean]\label{th:mask}
For every $n\ge2$,
\[
 \frac{n^2}{4608(\log n)^2}\le U(n)\le\umin(n).
\]
There is an absolute $A>0$ such that for all powers of two $n\ge2$,
$\umin(n)\le A n^2/(\log n)^2$.
\end{theorem}

\subsection{Counting signed differences}

Let $n>0$, $H,Y\in\Hn$, and $D=(H-Y)/2$. Let $d$ be its number
of nonzero entries. A row basis is a set of actual rows forming a
basis of the row space, and likewise for columns.

\begin{lemma}[Lean]\label{lem:basis}
If $D$ vanishes outside $R\times C$, it has a row basis containing
at most $|C|d/n$ nonzeros in total and a column basis containing at
most $|R|d/n$.
\end{lemma}

\begin{proof}
Every column outside $C$ is shared by $H$ and $Y$, hence perpendicular
to every column of $D$. The column space of $D$ lies in the span
of the columns of $H$ indexed by $C$. Those columns divided by
$\sqrt n$ are orthonormal and the projection onto their span has
every diagonal entry $|C|/n$. The projection onto the column space
of $D$ has no larger diagonal entries.

Write $Q$ for a matrix whose $k$ columns form an orthonormal basis
of that space. At $k=0$ use the empty basis. Otherwise give a
$k$-set $J$ of row indices weight $\det(Q[J,*])^2$. The weights
sum to one by Cauchy-Binet. Zeroing row $i$ of $Q$, originally
$q_i$, removes just the weights that contain $i$. The sum left
is $\det(I-q_i\tr q_i)=1-\|q_i\|^2$ by the rank-one determinant
identity. Thus the inclusion probability of $i$ is
$(QQ\tr)_{ii}\le |C|/n$. A positive weight implies that the
selected rows form a basis of the row space of $D$, since
$D=Q(Q\tr D)$ and $Q\tr D$ has rank $k$. Averaging the selected
nonzero counts gives the row bound. Apply the same argument to
$D\tr$ for the column bound.
\end{proof}

\begin{proposition}[Lean]\label{pr:diffcount}
Let $n>0$, and fix sets $R,C$ each of size $r$. The set of signed
differences $(H-Y)/2$ supported in $R\times C$ with exactly $d$
nonzeros is finite and has size at most
$(2n^2+1)^{2\lfloor rd/n\rfloor}$. If $d>0$ and the set is
nonempty, $\lfloor rd/n\rfloor\ge1$.
\end{proposition}

\begin{proof}
Record the locations and signs of the nonzeros on the two bases from
Lemma~\ref{lem:basis}. Use one list per basis and pad each with blanks
to length $\lfloor rd/n\rfloor$. There are $2n^2+1$ symbols per place.
A basis contains no zero line, so the lists determine the index sets.
If $D,E$ have the same lists, write row $i$ of $D$ in its recorded
basis with coefficients $u_a$ and column $j$ of $E$ in its recorded
basis with coefficients $v_b$. Then, with $a,b$ ranging over the
recorded rows and columns,
\[
 D_{ij}=\sum_a u_a E_{aj}=\sum_{a,b}u_a v_b D_{ab}
       =\sum_b v_b E_{ib}=E_{ij}.
\]
A nonzero difference needs an occupied place in both lists.
\end{proof}

\begin{proposition}[Lean]\label{pr:halfsquare}
For integers $n>0$ and $0\le r\le n$, if
$3r\log(2n^2+1)\le n\log 2$, some safe mask has at least $r^2/2$ cells.
\end{proposition}

\begin{proof}
Choose a subset of an $r\times r$ square uniformly. For weight $d>0$
put $t=\lfloor rd/n\rfloor$ and $A=2n^2+1$. If the weight occurs,
Proposition~\ref{pr:diffcount} gives $t\ge1$, so
$(2t+1)\log A\le 3t\log A\le d\log2$. A specified difference is
hidden with probability $2^{-d}$, giving cost at most $1/A$ per
weight. Fewer than half the subsets are unsafe because there are at
most $n^2$ weights. Complementation in the square then pairs two safe
subsets. Take the larger one.
\end{proof}

For the lower bound in Theorem~\ref{th:mask}, put $z=n/(24\log n)$.
Since $2n^2+1\le n^4$ and $\log 2\ge1/2$, $r=\lfloor z\rfloor$
satisfies Proposition~\ref{pr:halfsquare}. For $z\ge2$ use
$r\ge z/2$. For $z<2$, a single hidden cell is safe by the distance
bound and $z^2/8<1$. The inequality $U(n)\le\umin(n)$ follows by
inclusion of the admissible masks.

\subsection{Forcing minimum trades}

\begin{lemma}[Lean]\label{lem:embed}
Let $\ell,b$ be powers of two, including one. Let $a>0$ admit an
integer Hadamard matrix with a specified all-positive column and
suppose $n=\ell ab$. Any $\ell$ prescribed rectangles of size
$a\times b$ with disjoint row sets and disjoint column sets are the
exact $n$ disagreements of two real Hadamard matrices.
\end{lemma}

\begin{proof}
Take a skew Hadamard matrix $S$ of order $\ell$, so $S+S\tr=2I$.
Starting with $[1]$, the replacement
$S\mapsto\left(\begin{smallmatrix}S&S\\-S\tr&S\tr\end{smallmatrix}\right)$
doubles the order and preserves both identities
\cite[Section~6]{N}. Let $U$ have order $a$ with positive column
$j_0$, and let $W$ be the Walsh matrix of order $b$ with first
row and column positive. In $S\otimes U\otimes W$ use rows
$(i,x,0)$ and columns $(j,j_0,y)$. The resulting blocks have
constant sign $S_{ij}$. Negate the matched blocks $i=j$.
This is the block converse in \cite[Section~3]{Ftr}. The contribution
of the selected columns to the Gram of the selected rows is unchanged
because $S-2I=-S\tr$. For each unselected row the last index is nonzero
and the sum over each selected column group vanishes by orthogonality
in $W$. Thus the Gram across the boundary is also unchanged.
Independent label permutations put the rectangles in the prescribed
positions. An arbitrary Hadamard factor can be normalized to have
a positive column by row signs.
\end{proof}

\begin{theorem}[Paper proof]\label{th:factor}
There is an absolute $A>0$ such that if $n=hm$ with $h$ a Hadamard
order and $m\ge2$ a power of two, then
$\umin(n)\le A n^2/\log^2 m$.
\end{theorem}

\begin{proof}
Regard the mask as a bipartite graph with $e$ edges. We use the
following finite averaging bound. In a graph on at most $R$ vertices
on each side with at least $qR^2$ edges, if $q>0$ and
$1\le b\le qR/2$, some $b$ distinct columns have at least
$R(q/2)^b$ common rows. Pad with isolated vertices. For a row of
degree $d$ the probability of belonging to the common neighbourhood
of a uniformly chosen $b$-set is at least
$(\max(0,d-b)/R)^b$, by the falling factorial formula.
The mean of $\max(0,d-b)$ is at least $qR/2$. Convexity gives
the claim. The sample room condition implies that the required
$b$-set exists in the padded graph, and the positive common
neighbourhood excludes padded columns.

Put $T=n/\log m$. Consider a subgraph on at most $R$ rows and
$R$ columns whose row degrees are at most $2e/R$, with
$T\le R\le2n$. Write $w=R/T$ and its edge count as $pR^2$.
If $p<w^{-3}$ its edge count is less than $T^2/w$. Otherwise take
\[
 a=h\,2^{\lfloor(\log_2 m)/4\rfloor},\qquad
 b=\text{largest power of two at most }
       \frac{\log m}{8\log(4/p)} .
\]
For large $m$ these choices work uniformly. Indeed
$1\le w\le 2\log m$, $\log(4/p)\le3\log(4w)$, and
$(a/h)b\le m$. Thus $\ell=n/(ab)$ is a power of two, and a tensor
with a Walsh factor supplies order $a$. Also
\[
 pR\ge n/(4\log^3 m)\ge4b,\qquad
 R(p/4)^b\ge Tm^{-1/8}\ge a .
\]
While at least half the original edges remain, apply the averaging
bound with $q=p/2$ to find a rectangle and delete its rows and
columns. If the mask excludes minimum trades, there cannot be
$\ell$ such disjoint rectangles by Lemma~\ref{lem:embed}. Each
deletion costs at most $2ae/R+bn$ edges. Therefore in this case
\[
 pR^2\le 2\ell(2ae/R+bn)
       =\frac{4ne}{bR}+\frac{2n^2}{a}
       \le 192e\frac{\log(4w)}{w}+\frac{4n^2}{m^{1/4}} .
\]

Order the two sides by decreasing degrees. Let $r=\lceil2^{20}T\rceil$
and use the square of ranks at most $r$ followed by bands of radii
$R=2^j r$, up to the first radius reaching $n$. Each new edge has an
endpoint of rank greater than $R/2$, whose degree is at most $2e/R$.
Apply the subgraph bound to those edges on the row side and after
transposition on the column side. There are $O(\log m)$ bands.
The coefficient of $e$ sums to at most
\[
 \frac{384}{2^{20}}\sum_{j\ge1}
       \frac{\log(4\cdot2^j\cdot2^{20})}{2^j}<\frac12,
\]
because $\log(4w)/w$ decreases for $w\ge1$.
The sparse charges sum to $O(T^2)$, and the sum of $4n^2/m^{1/4}$
over the bands and both orientations is $o(T^2)$.
The starting square has at most $r^2=O(T^2)$ edges. Hence
$e\le e/2+O(T^2)$. Bounded $m$ is covered by increasing $A$ and
using $e\le n^2$.
\end{proof}

For $h=1$, the preceding proof gives the dyadic upper bound in
Theorem~\ref{th:mask}. The dyadic band choices, packing and summation
are formalized. The change of scale from $n$ to $m$ in
Theorem~\ref{th:factor} is on paper. If $m\ge n^\delta$ for fixed
$\delta>0$, the upper bound has the order of the general lower bound
for $U(n)$.

\begin{theorem}[Paper proof]\label{th:mask4}
As $n$ tends to infinity through Hadamard orders congruent to four
modulo eight,
\[
 \frac{\umin(n)}{n^2}\longrightarrow\frac1{\sqrt2}.
\]
\end{theorem}

\begin{proof}
Two rows cannot have $n/2$ common holes in an admissible mask.
Otherwise a column permutation puts the disagreement half of two
Hadamard rows in those holes, and exchanging the rows gives a
minimum trade \cite[Proposition~1.3 and its proof in Section~6]{K}.
For column hole counts $d_j$ with mean $\bar d$, double counting
row pairs and using convexity gives
\[
 n\bar d(\bar d-1)\le \sum_j d_j(d_j-1)
 \le n(n-1)(n/2-1).
\]
This bounds $\bar d/n$ above by $1/\sqrt2+o(1)$.

For the lower bound keep a whole row and column visible and hide
other entries independently with a fixed probability
$0<q<1/\sqrt2$. The visible cross meets every whole line, every
opposite-sign exchange of two lines and every skew diagonal.
By \cite[Theorem~1 and Section~3]{Ftr}, the remaining minimum
trades are rectangles of area $n$ with both sides even.
Let $s$ be the shorter side. For each fixed even $2\le s<16$,
the common hole count for $s$ rows is bounded by a binomial
variable with parameters $n,q^s$. Since
$q^s<2^{-s/2}\le1/s$, its probability of reaching $n/s$ is
exponentially small in $n$, by applying exponential Markov to
the binomial generating function. This covers the polynomially
many choices for $s<16$ on either axis. For $16\le s\le\sqrt n$
dividing $n$, the logarithm of the number of placements in one
orientation is at most
\[
 s\log(en/s)+(n/s)\log(es)
 \le o(n)+n\log(16e)/16,
\]
uniformly in $s$, where $e=\exp(1)$ in this display.
Each placement is hidden with probability at most $q^n$.
Since $\log(16e)/16<\log\sqrt2$, the union bound tends to zero.
The fraction of hidden cells tends to $q$ in probability by
the variance bound. Let $q$ approach $1/\sqrt2$.
\end{proof}

There are arbitrarily large orders in this class, for instance
$3^{2j+1}+1$ by the Paley construction cited in \cite[Section~1]{N}.
Theorem~\ref{th:mask4} concerns the obstruction from minimum
trades. Larger trades can constrain $U(n)$ further.

\subsection{Retaining visible distance}

For any two arrays let $d_M$ be the number of their disagreements
outside $M$.

\begin{proposition}[Lean]\label{pr:finitevis}
Let $n\ge2$ and $l\ge1$ be integers and let $0\le r\le n$ be an
integer. Write $s=lr$ and $L=2^{3l}$. If $s\le n$,
$64s\log n\le n$ and $Ln^2<2^n$, there is a mask with
$L|M|\ge r^2$ and $l\,d_M(H,Y)+n\ge ln$ for all distinct
$H,Y\in\Hn$.
\end{proposition}

\begin{proof}
Use a square $A\times A$ of side $r$. If a trade meets $u$ rows,
each such row has at least $n/u$ changes. Indeed, its signed half
difference $x$ has $k>0$ nonzeros and is orthogonal to the
unchanged rows. Hence $nk=\|Hx\|^2\le uk^2$
\cite[Section~3]{Ftr}. For $u>s$ the affected rows outside
the square already contribute at least $(u-r)n/u\ge(1-1/l)n$
visible disagreements. Transposition gives the same bound on
the other axis. A support violating the desired distance thus
meets at most $s$ rows and at most $s$ columns. Its weight $d$
is at least $n$.

Pad both affected sets to size $s$. There are at most $n^{2s}$
choices of padded sides, so Proposition~\ref{pr:diffcount} bounds
the number of supports of weight $d$ by
\[
 n^{2s}(2n^2+1)^{2\lfloor sd/n\rfloor}\le2^d .
\]
For the last step use $\log(2n^2+1)\le4\log n$, $d\ge n$ and
$64s\log n\le n$. The resulting logarithm is at most $10d/64$.
Colour the square independently and uniformly with $L$ colours.
If hiding a colour leaves too few visible differences, a subset
of at least $d/l$ cells of some support has that colour. For
a given colour and support there are at most $2^d$ subsets to
consider, and each qualifying subset has probability at most
$L^{-d/l}=2^{-3d}$. Summing over weights, colours and supports
costs at most $Ln^2 2^{-n}<1$. A largest colour class in a
successful colouring has size at least $r^2/L$. This proof places
the witness in the chosen square. The exported statement gives
its area and separation.
\end{proof}

\begin{theorem}[Lean]\label{th:visible}
For each real $0<\epsilon<1$ there are $c_\epsilon>0$ and a
natural $N$ such that for every $n\ge N$ some mask $M$ has
$|M|\ge c_\epsilon n^2/(\log n)^2$ and
$d_M(H,Y)\ge(1-\epsilon)n$ for all distinct $H,Y\in\Hn$.
\end{theorem}

\begin{proof}
Fix an integer $l>\max(1,1/\epsilon)$ and take
$r=\lfloor n/(64l\log n)\rfloor$. The hypotheses of
Proposition~\ref{pr:finitevis} eventually hold. Then
$r\ge n/(128l\log n)$, yielding the claim with
$c_\epsilon=1/(2^{3l}(128l)^2)$.
\end{proof}

\begin{proposition}[Lean]\label{pr:visunique}
Let every distinct pair in $\Hn$ have $d_M$ at least $b$, for a
real $b$. Let $e,h$ be nonnegative integers with $2e+h<b$, and let
$E$ be a further erased set with $|E|\le h$. For any received
array $X$ and $H,Y\in\Hn$, if
$d_{M\cup E}(X,H),d_{M\cup E}(X,Y)\le e$, then $H=Y$.
\end{proposition}

\begin{proof}
The visible disagreements between $H$ and $Y$ lie in $E$ or
in the union of the two mismatch sets with $X$. Thus their
visible distance is at most $h+2e$.
\end{proof}

In particular the masks in Theorem~\ref{th:visible} give uniqueness
when $2e+h<(1-\epsilon)n$. At powers of two their hidden area has
the optimal order by Theorem~\ref{th:mask}.

\section{Listing near a sign square}\label{sec:list}

For $C\ge1$ let $L_C(X)=\{H\in\Hn:d(X,H)\le Cn\}$. The
centre $X$ can be any sign square. Kline's sparse range bound implies
$\log\max(1,|L_C(X)|)=O_C(\sqrt n\log^2(2n))$
\cite[Section~5, Proposition~5.2]{K}. The following count replaces
the factor $\sqrt n$ by a constant. The search underlying it uses
the cubic score studied by Kolpakov \cite[What the score measures]{Kol}.
We estimate a term in its error and then erase the cells where the
rounded prediction may still be wrong. Kolpakov's deterministic
decoder for fewer than $n/2$ sign errors addresses the unique-decoding
radius \cite[Recognizing and recovering individual rows]{Kolrad}.

\begin{theorem}[Lean]\label{th:listcount}
For each real $C\ge1$ there is a natural $A$ such that, for every
$n\ge2$ and sign square $X$ of order $n$, the filtered repair list
using exhaustive completion of each accepted partial square has
membership exactly $L_C(X)$ and at most
$2^{A(\lfloor\log_2(2n)\rfloor+1)^2}$ members. The record search
uses radius bound $\lceil C\rceil$ and the filter uses the integer
cutoff $\lfloor Cn\rfloor$.
\end{theorem}

\begin{theorem}[Paper proof]\label{th:listsearch}
For every fixed integer $D\ge1$ there is a deterministic algorithm
taking a sign square $X$ of positive order $n$ and a nonnegative
integer cutoff $k\le Dn$. It lists precisely the labelled Hadamard
matrices at distance at most $k$ in
$\exp(O_D(\log^2(2n)))$ bit operations.
\end{theorem}

The list may be empty. If it is nonempty, its least distance is the
distance to a nearest Hadamard matrix, and ties between nearest
members are possible.

\subsection{Producing partial squares}

For the coverage argument fix any positive-distance target $H$ in
the ball of radius $Cn$ for a rational bound $C\ge1$. Write
$X=H+2E$, and let $t,r_i,c_j$ count the total edits and the
edits in row $i$ and column $j$. Thus $E_{ij}$ is either zero or
$X_{ij}$. Put $A=XX\tr-nI$ and $F=EH\tr E$. Expanding and using
$H\tr H=nI$ gives
\[
 AX=2nE+2XE\tr X+4F,\qquad |F_{ij}|\le r_i c_j .
\]
On a uniformly sampled edited cell $(a,b)$, the sign
$X_{ib}X_{ab}X_{aj}$ has mean $(XE\tr X)_{ij}/t$. For $m$
independent draws with replacement let $Z_{ij}$ be $t$ times
the sample mean. Hoeffding's inequality \cite[Theorem~2]{Hoeff}
bounds the chance of error exceeding $n/8$ at a fixed cell by
$2\exp(-m/(128C^2))$. Thus $m=O_C(\log(2n))$ suffices for some
record of $t$ and the sampled coordinates to give simultaneous
accuracy. Each record can be read using $X$ alone.

Round $((AX)_{ij}/2-Z_{ij})/n$ to the nearer of zero and $X_{ij}$,
choosing zero at a tie. A wrong decision with an accurate record
requires $|F_{ij}|\ge n/8$: if $|F_{ij}|<n/8$, the error in the
quantity being rounded is at most $1/8+2/8<1/2$.
This also gives the direct cubic list for the small-load case.
Enumerate just the cubic records, insert $X$ as a candidate,
and keep exactly proposed Hadamard matrices within the cutoff
whose true edit counts satisfy $r_ic_j<n/8$ for all $i,j$.

To locate the remaining uncertain cells set
\[
 L=4C,\quad b=32L,\quad \eta=1/(64b^2),\quad K=2+8C.
\]
The operator norm satisfies $\|X\|_{\mathrm{op}}^2\le Kn$ by
$X=H+2E$ and $\|E\|_F^2=t\le Cn$. Since
$A=2EH\tr+2XE\tr$, its squared Frobenius norm is at most
$8(1+K)nt$. The observable scores
$g_i=\sum_k A_{ik}^2/(\eta n)$ consequently sum to at most
$8(1+K)Cn/\eta$.

For each row $i$ for which some $j$ has
$|F_{ij}|\ge n/8$ and $r_i c_j\le Ln$, we want an upper
estimate of $r_i$. Use $g_i$ directly when $g_i\ge r_i$.
Otherwise put $r=r_i>0$ and $S=EH\tr$, and consider
$F_{ij}=\sum_k S_{ik}E_{kj}$. The indices with $r_k>16Cr$
are at most $n/(16r)$ and cost at most $n/16$ in absolute
contribution, since $|S_{ik}|\le r$. Indices with
$|S_{ik}|<r/b$ cost at most $r c_j/b\le n/32$.
At least $n/(32r)$ contributing indices remain.
Among all indices at most $n/(64r)$ have
$|A_{ik}|\ge r/b$, by $g_i<r$. On the remaining indices,
$A_{ik}/2=S_{ik}+(XE\tr)_{ik}$ gives
\[
 r/(2b)\le |(XE\tr)_{ik}|\le r_k\le16Cr .
\]
A draw of $k$ with probability $r_k/t$ finds one of these
indices with probability at least $p_0=1/(128bC)$. In
particular, a witness meets both the load floor $r_i/(2b)$
and the true normalized score condition
$|(XE\tr)_{ik}|/r_k\ge\alpha=1/(32Cb)$.

A row record contains the sampled label $k$, its load $r_k$ and
a constant number of independent uniform edited columns in that
row. The sample mean of $X_{i\ell}X_{k\ell}$ estimates
$(XE\tr)_{ik}/r_k$ with probability of error at least
$\alpha/4$ bounded by $p_0/16$, using the variance bound
$1$ per draw and Chebyshev. For row $i$ call a draw passing
when the estimated magnitude is at least $\alpha/2$.
Call a passing draw false when the true magnitude is less than
$\alpha/4$. A draw is a passing witness with probability at
least $p_0(1-p_0/16)$ where a witness is needed, and a false
pass has probability at most $p_0/16$ at every row. With
$O_C(\log(2n))$ independent row draws, a union bound with
Hoeffding's inequality gives a record with at least a $p_0/2$
fraction of passing witnesses at every row needing them and at most
a $p_0/4$ fraction of false passes at every row.

Let $h_i$ be the largest recorded load such that at least a
$p_0/2$ fraction of draws pass at that load or above, or zero
if none passes the test. Take $u_i=\max(g_i,2bh_i)$. This
dominates $r_i$ where required. If $h_i>0$, at least a
$p_0/4$ fraction of draws pass at load at least $h_i$ and true
magnitude at least $\alpha/4$. For a fixed sampled $k$ with
$r_k>0$,
\[
 \sum_i ((XE\tr)_{ik})^2\le Knr_k .
\]
Hence at most $16Kn/(\alpha^2r_k)$ rows have such true magnitude.
Charging $h_i$ across its qualifying draws, with $h_i\le r_k$ on
each, gives $\sum_i h_i\le64Kn/(p_0\alpha^2)$. The inferred
loads therefore sum to at most $M_Cn$, where
\[
 M_C=8(1+K)C/\eta+128bK/(p_0\alpha^2).
\]
The transposed argument gives $v_j$ with the same mass bound.

With $P$ the set of predicted edits, form
\[
 U=P\cup\{(i,j):u_iv_j\ge n/8\}.
\]
For a good record, $|P|\le (C+8C^2)n$ since a false positive
requires $r_ic_j\ge n/8$ and $\sum_{ij}r_ic_j=t^2$. The second
set has size at most $8M_C^2n$. It marks all wrong predictions
with true load product in $[n/8,Ln]$. An edit in row $i$ outside
$U$ must have $r_ic_j>Ln$. There are at most $r_i/4$ columns
with that property since $\sum_j c_j\le Cn$. Thus twice the
count $a_i$ of marks in row $i$ of $U$ dominates $r_i$.
Twice the column count $b_j$ dominates $c_j$ by transposition.
Use the final holes
\[
 G=\{(i,j):32a_i b_j\ge n\},\qquad |G|\le 32|U|^2/n.
\]
Every wrong prediction is now a hole. The good record therefore
preserves every entry of $H$ outside $G$. Reject records that
exceed the proved mass, mark size or hole budgets. The hole
budget is $Bn$ for an integer $B$ depending only on $C$.
On every accepted record, sorting columns by decreasing $b_j$
makes each row's holes a prefix. This nesting property holds
for arbitrary guesses in the record.

\subsection{Completing the predicted square}

\begin{proposition}[Lean]\label{pr:nested}
Let a partial sign square have order $n>0$ and row hole sets
ordered by inclusion. If its total number of holes is at most
$Bn$ for an integer $B\ge1$, every set of labelled Hadamard
completions has size at most $2^{16B^2}$.
\end{proposition}

\begin{proof}
Order columns so each row's holes are a prefix. Visit rows in
increasing order of their number of holes $f_i$, checking the
complete rows first. Keep only orthogonal accepted sign rows that
extend the prescribed entries. For each power of two $t\le n$,
group the rows having $t\le f_i<2t$ and let $R_t$ count
all rows with $f_i\ge t$. At the start of the group let $A$
contain the $n-R_t$ accepted rows. The space $V$ of vectors
supported on the first $\min(2t,n)$ coordinates and orthogonal
to these rows has dimension at most $k_t=\lfloor 2tR_t/n\rfloor$.
Indeed its projection is dominated by $I-A\tr A/n$, whose
diagonal is $R_t/n$, and vanishes off those coordinates.
This is the projection estimate used for one row in
\cite[Section~5, Lemma~5.1]{Stuck}.

At each node solve the affine system imposing orthogonality
to the accepted rows and agreement with known entries.
Its direction space lies in the current $V$ obtained by
adding the subsequent orthogonality constraints of the group.
Try signs on a set of free coordinates determining the row,
at most $k_t$, and keep all sign solutions. If two feasible
rows $x,y$ differ, $x-y\in V$ and
$x\tr(x-y)=2d(x,y)>0$. Appending any feasible row therefore
lowers the dimension at a branching node, by taking another
feasible row as $y$. Each group has at most $k_t$ branching
nodes along a path, each with at most $2^{k_t}$ children.
This gives at most $2^{k_t^2}$ leaves per incoming node,
including paths ending early.

Each row with $f_i>0$ contributes $\sum_{t\le f_i}t<2f_i$
to $\sum_t tR_t$, with $t$ a power of two. Hence
$\sum_t k_t\le4B$ and $\sum_t k_t^2\le16B^2$. Multiplying
the leaf bounds gives the count.
\end{proof}

The same search lists the completions in $2^{O(B^2)}n^{O(1)}$
bit operations. There are at most $(n+1)2^{16B^2}$ nodes even
with early rejections. Trying the failed sign assignments costs
at most another factor $2^{4B}$ at each node. Each system is
rebuilt from sign rows and coordinate constraints. Fraction-free
elimination and back substitution have polynomial bit cost because
their minors have $O(n\log(2n))$ bits by the determinant bound.
The general completion count and listing procedure in
\cite[Section~5, Theorem~5.5 and Proposition~5.6]{Stuck}
cover arbitrary erasure patterns. The nested search uses the
same row order on every path and gives a direct solver for the
holes encountered here.

To prove Theorems~\ref{th:listcount} and~\ref{th:listsearch},
enumerate the edit count, the cubic sample and the two
line records at the lengths above, allowing repetitions.
For the algorithm use $C=D$. All record coordinates and loads
have at most $n^2+1$ possibilities each, with
$O_D(\log(2n))$ entries per record. The record checks use
exact rational arithmetic. For fixed $D$, the sample counts
and the denominators and magnitudes in the dot products,
quantiles and thresholds have polynomial bounds in $n$.
Complete the partial squares of accepted records and insert
$X$ itself for the zero-distance case. At $n=1$ check both signs
directly. Finally test the Gram identities and the input cutoff,
and remove duplicates. Each possible target has a preserving
record, so the verification gives exact membership. With $N$
records, the total number of proposals is at most $2+N2^{16B^2}$
if each partial square contributes its distinct completions.
Even pairwise deduplication takes polynomial time in this bound
and $n$. The exhaustive solver used in the Lean membership and
count theorem yields the same finite list. The direct nested
procedure and the bit-cost argument give the time bound on paper.

\subsection{Walsh lists and fresh observations}\label{sec:fresh}

\begin{proposition}[Lean]\label{pr:graphtrades}
For every natural $k$ put $n=2^k$, $a=\lfloor k/2\rfloor$ and
$b=k-a$. On $\F^a\times\F^b$ the Walsh matrix
$X_{uv}=(-1)^{u\cdot v}$ is Hadamard and has a family of
$N=2^{ab}$ distinct Hadamard neighbours at distance exactly $n$.
\end{proposition}

\begin{proof}
For every binary $b\times a$ matrix $M$ use the rectangle
\[
 S_M=\{(x,Mx):x\in\F^a\}\times\{(-M\tr y,y):y\in\F^b\}.
\]
These are subspace rectangles as in \cite[Theorem~11.5 and its
proof]{Stuck}. The two sides are a subspace and its annihilator
for the binary dot product. The rectangle is positive and has
area $n$. Negate it to obtain $H_M$. For a changed and an
unchanged row the sum of products over the selected columns
vanishes by character orthogonality, so the switch preserves
the Gram. The affected rows determine $M$. This gives exactly
$N$ distinct neighbours.
\end{proof}

In particular the largest $L_C(X)$ for fixed $C\ge1$ has size
$\exp(\Theta_C(\log^2 n))$ along powers of two. We now fix
$X$ and $H\in L_C(X)$ before obtaining new data. Conditional
on $X,H$, observe each cell independently with probability $p$,
then independently flip a retained sign with probability
$(1-\rho)/2$. Use $Z$ for the resulting ternary array, with
zero for erasure. Denote this law at $H$ by $P_H$. Count
disagreements on the nonzero entries of $Z$.

\begin{theorem}[Lean]\label{th:fresh}
For each real $C\ge1$ there is $A_C>0$ with the following
property. Let $n\ge2$, $X$ be a sign square of order $n$,
$H\in L_C(X)$, and $0\le p,\rho\le1$. If
$np\rho^2\ge A_C\log^2 n$, the probability that any other
member of $L_C(X)$ ties or beats $H$ in disagreements with
the fresh observations is at most $n^{-2}$.
\end{theorem}

\begin{proof}
At a differing cell, the disagreement score of $H$ minus
that of a competitor is $W\in\{0,-1,1\}$ on erasure, correct
observation or flip, respectively. Then $\E W=-p\rho$ and
$\E W^2=p$. Using $e^t\le1+t+t^2$ for $|t|\le1$ gives
$\E e^{\rho W/2}\le e^{-p\rho^2/4}$. A rival at distance $d$
ties or wins with probability at most $e^{-p\rho^2 d/4}$ by
independence and exponential Markov. This is the pair estimate
of \cite[Remark~1.8 and Section~6]{K} for this channel.
Since $d\ge n$, the union bound is at most
$|L_C(X)|e^{-np\rho^2/4}$. Theorem~\ref{th:listcount} gives
$\log |L_C(X)|\le B_C\log^2(2n)$ for a constant $B_C$.
Now $\log(2n)\le2\log n$ and $\log n\ge\log2$, so
$A_C=16B_C+8/\log2$ suffices.
\end{proof}

Minimizing disagreements thus recovers $H$ with error at most
$n^{-2}$ for any tie rule. Listing and one scan of the observations
per candidate take quasipolynomial time by Theorem~\ref{th:listsearch}.

\begin{theorem}[Lean]\label{th:freshnoisy}
Use $k,n,a,b,X,N$ as in Proposition~\ref{pr:graphtrades}.
There exists a family $\mathcal F$ of $N$ Hadamard matrices
at distance $n$ from $X$ such that for all $0\le p\le1$,
$0\le\rho<1$ and pairwise disjoint decision events $(D_Y)_{Y\in\mathcal F}$,
\[
 \frac1N\sum_{Y\in\mathcal F}P_Y(D_Y)
 \le \sqrt{\frac{(1+4p\rho^2/(1-\rho^2))^n}{N}} .
\]
For any real $\rho_0<1$, along sequences of real parameters with
$p\ge0$, $0\le\rho\le\rho_0$ and
\[
 np\rho^2\le \frac{1-\rho_0^2}{64\log2}\log^2 n
\]
eventually, the bound tends to zero as $k\to\infty$.
\end{theorem}

\begin{proof}
On paper take the family in Proposition~\ref{pr:graphtrades}.
For $Y$ at distance $n$, put $L_Y=dP_Y/dP_X$ on the common
support. At a changed cell with $p>0$ the masses
$u=p(1+\rho)/2$ and $v=p(1-\rho)/2$ exchange places, giving
a second moment factor $1-p+v^2/u+u^2/v$.
The other cells contribute one. Multiplying, and using the
point mass directly when $p=0$, gives
$\E_X L_Y^2=(1+4p\rho^2/(1-\rho^2))^n$.
Cauchy-Schwarz on the disjoint events gives
\[
 \frac1N\sum_Y\E_X[L_Y1_{D_Y}]
 \le \frac1N\sqrt{\Big(\sum_Y\E_X L_Y^2\Big)
                       \Big(\sum_Y P_X(D_Y)\Big)} .
\]
The second sum is at most one. Under the rate bound the logarithm
of the numerator inside the square root is at most
$\log^2 n/(16\log2)$, whereas
$\log N=\log^2 n/(4\log2)+O(1)$.
\end{proof}

For an estimator using an independent random seed, apply the
inequality for each seed and average. Hence worst case success
tends to zero even if the estimator has the centre and whole
list. The formal statement quantifies existentially over the
neighbour family. The explicit graph trades above witness it on paper.

\begin{theorem}[Lean]\label{th:freshclean}
Let the target be the Walsh centre $X$ of
Proposition~\ref{pr:graphtrades}. For each $k$ let $0\le p<1$
and observe cells independently with probability $p$, with no
flips. Let $Z_0$ count supports $S_M$ entirely missed by
the observations and put $\lambda=-n\log(1-p)$. As $k\to\infty$,
$\Pr(Z_0>0)$ tends to one if $\log N-\lambda\to+\infty$,
and to zero if $\lambda-\log N\to+\infty$.
\end{theorem}

\begin{proof}
For $M,M'$ with difference of rank $t$, the two sides of the
intersection are indexed by the kernels of $M-M'$ and its
transpose. Hence $|S_M\cap S_{M'}|=2^{a-t}2^{b-t}=n/4^t$.
Two rectangles are both missed when their union is erased.
For a uniform binary $b\times a$ matrix $D$ this gives
\[
 \E Z_0=Ne^{-\lambda},\qquad
 \frac{\E Z_0^2}{(\E Z_0)^2}
   =\E_D\exp(\lambda/4^{\operatorname{rank}D}).
\]
Above the threshold the first moment tends to zero.
Below it rank zero contributes $e^\lambda/N=o(1)$.
Put $T=\lfloor k/8\rfloor$. Maps of rank at most $T$ factor
through $\F^T$, so at most $2^{kT}$ such maps exist. The
positive ranks through $T$ contribute at most
$2^{kT}e^{\lambda/4}/N\le 2^{kT-3ab/4}=o(1)$.
At higher ranks the multiplier tends uniformly to one since
$\lambda/4^T\le\log N/4^T$. Apply
$\Pr(Z_0>0)\ge(\E Z_0)^2/\E Z_0^2$.
\end{proof}

A missed support leaves both $X$ and $H_M$ consistent, for
every $C\ge1$. Thus the lower limit concerns unique consistency
in the full list. The upper limit rules out the displayed
family of rivals. Whether a clean-sample estimator can succeed
with fewer observations remains a separate question.

\section{Recovery from products of rows}\label{sec:products}

For $H\in\Hn$ define
\[
 T(i,a,b,k)=\frac1n\sum_{\ell}H_{i\ell}H_{a\ell}H_{b\ell}H_{k\ell}.
\]
These are the coefficients of the pointwise product $H_iH_aH_b$
in the row basis. When $i,a,b$ are distinct, the coefficients at
$i,a,b$ vanish by orthogonality. Parseval gives
$\sum_k T(i,a,b,k)^2=1$. We use the same independent observation
law as in Section~\ref{sec:fresh}, but the data consist only of
$Z$, the channel parameters and a sparsity parameter.

\begin{theorem}[Lean]\label{th:products}
Fix a finite linearly ordered label set of cardinality $n\ge4$
and a Hadamard square $H$ on it. Let $s$ be a positive integer.
Suppose for each distinct $i,a,b$ there is a set $S$ of at most $s$
indices with $\sum_{k\notin S}|T(i,a,b,k)|\le1/16$. Let
$0<p,\rho\le1$ and use independent
erasures and flips as above. If
\[
 np^4\rho^8\ge65536s^2\log n,
\]
the decoder defined below returns all labelled entries of $H$ with
probability at least $1-3/n^2$.
\end{theorem}

The order on the labels can be chosen arbitrarily before observation.
It fixes the order for the greedy packing and the voting blocks.
For target column $j$ estimate the coefficient by
\[
 E(i,a,b,k,j)=\frac{\sum_{\ell\ne j}
             Z_{i\ell}Z_{a\ell}Z_{b\ell}Z_{k\ell}}{np^4\rho^4}
\]
for four distinct rows, setting the repeated output indices to zero
when $i,a,b$ are distinct. Retain estimates of magnitude at least
$1/(8s)$, writing $w_k$ for the estimate if retained and zero
otherwise. For fixed $i,j$, each pair $a<b$ avoiding $i$ gives a
group containing $a,b$ and the retained indices for $(i,a,b)$.
Scan these pairs in decreasing lexicographic order and keep a group
if it is disjoint from all groups already kept. Take the kept
pairs in increasing lexicographic order. For each such pair form the
score
\[
 Y=\frac{Z_{aj}Z_{bj}\sum_k w_kZ_{kj}}{(p\rho)^3}.
\]
Use consecutive full blocks of $\lceil80/(p^3\rho^6)\rceil$
scores. The output is $+1$ if strictly more than half of the
block sums are positive, and $-1$ otherwise. With a nonempty set
of blocks this is the sign of the lower median, with zero assigned
to $-1$.

\begin{proof}[Proof of Theorem~\ref{th:products}]
For four distinct rows, each unscaled summand of $E$ has second
moment $p^4$. Its centred version $V$ has $|V|\le2$ and
$\E e^{tV}\le \exp(t^2p^4)$ for $|t|\le1/2$ by the elementary
exponential inequality used above. The expectation of $E$ differs
from $T$ by at most $1/n$ because one column is omitted.
The rate implies $n\ge32s$. Using $t=\rho^4/(64s)$ in both
directions gives a probability of error above $1/(16s)$ of at
most $2e^{-np^4\rho^8/(4096s^2)}$. The union over at most $n^5$
estimates gives probability at most $2/n^2$.

Fix the observations outside column $j$ with all its estimates
within that error. A retained true coefficient has magnitude at
least $1/(16s)$. Hence each expansion has at most $2s$ retained
terms, since the tail outside its main set can supply at most $s$.
In the main set each coefficient costs at most $3/(16s)$ in
absolute error even if omitted. In the tail the cost is at most
its original mass $1/16$ plus the estimation errors on its at most
$s$ retained terms. Thus $\sum_k |w_k-T(i,a,b,k)|\le5/16$.

Each group has at most $2s+2$ members. A row label belongs to
at most $n-2$ groups as one of the designated pair. As a retained
index $k$, for each $a$ it has at most $2s$ choices of $b$,
because $T(i,a,b,k)=T(i,a,k,b)$ and each such coefficient has
magnitude at least $1/(16s)$. This bounds the incidence of a
label by $3ns$ groups. Each selected group therefore meets
at most $12ns^2$ of the original groups. Greedy selection meets
all $\binom{n-1}{2}$ candidates and retains at least $n/(64s^2)$.

Given the observations outside $j$, scores from the selected groups
are independent because they use disjoint cells in column $j$.
With $v=\sum_k w_k H_{kj}$ the score has mean $H_{aj}H_{bj}v$.
The true expansion shows that its mean multiplied by $H_{ij}$
is at least $11/16$. Its second moment is
\[
 \frac{(1-p\rho^2)\sum_k w_k^2+p\rho^2v^2}{p^3\rho^6}
 <\frac{2}{p^3\rho^6},
\]
because $\|w\|_2$ and $|v|$ are at most $21/16$. Chebyshev
gives probability at most $1/16$ that a block average has
incorrect sign or equals zero. If the vote fails, at least
half the full blocks are wrong or zero, so with $B$ full
blocks the failure bound is $2^B(1/16)^{B/2}=2^{-B}$.
The given rate implies $np^3\rho^6\ge65536s^2\log n$, since
$p\rho^2\le1$. The block width is at most $81/(p^3\rho^6)$,
so $B\ge4\log_2 n$ and the conditional failure probability
is at most $n^{-4}$.

For each cell the conditioning was only on the other columns,
whose data determine the accuracy event for that column.
Average the conditional bounds and sum over the $n^2$ cells.
Adding the probability of an inaccurate estimate gives $3/n^2$.
\end{proof}

\begin{proposition}[Lean]\label{pr:rowwork}
On a finite linearly ordered label set of size $n$, write
$p=a/b$, $\rho=d/e$ with positive integer numerators and
$a\le b$, $d\le e$. For every natural $s$ and integer input
array the shared numerator table and the indexed integer
decoder schedule count at most $13n^5+4n^4$ operations.
With $s>0$ the integer decoder agrees with the real score
decoder at every cell. Under the hypotheses of
Theorem~\ref{th:products} with this rational channel it has
the same success bound.
\end{proposition}

For implementation sum each four-row product once and subtract
the summand at $j$. Write $z$ for the resulting integer numerator
and set it to zero at the repeated indices. Comparison with the
retention threshold uses
\[
 n a^4 d^4\le8s |z| b^4 e^4 .
\]
The positive common scale cancels from the block sign tests.
Use integer block width $\lceil80 b^3 e^6/(a^3d^6)\rceil$.
The schedule forms the shared table, checks each threshold,
uses an occupied-label table for the greedy scan, and accumulates
integer scores and block sums. On ternary inputs the raw
numerators are bounded by $n$, the scores by $n^2$ and the
block sums by $n^4$. Including the arithmetic for the parameters,
the magnitudes have bit lengths polynomial in the input lengths.
Only full blocks are visited even when the width is larger than
the group count. Table addressing, finite ordering and integer
arithmetic then give polynomial bit complexity. This last
translation of the operation and operand bounds is on paper.

For a Walsh matrix the row product is the row at binary index
$i+a+b$, so $s=1$. More generally the coefficients of a tensor
product factor across the two matrices by separation of the
column sum. Tensoring Walsh with a fixed Hadamard square of order
$b$ gives $s\le b$. This gives vanishing observation density for
fixed positive $\rho$. Exact sparsity also persists under a
bounded number of disjoint closed-quadruple row switches. If
$H'=MH$ is a sign square and $M$ is orthogonal with at most $h$
nonzeros per row and column, a triple of new rows expands into
at most $h^3$ old triples. Each old triple uses at most $s$
old rows, with repeated triples using just one. Each old row
uses at most $h$ new rows by $M\tr$, giving support at most
$h^4s$. A round of disjoint row switches has $h\le4$ by the
reflection formula in Section~\ref{sec:lines}. Then $d$ such rounds
give support at most $\min(n,256^d s)$.

Kline's lower bounds for direct rounding of fitted scores
address a class built from entrywise and matrix products with
spatial coefficients allowed only in the final additive fit
\cite[Part~G, Section~1 and Scope and open problems]{Kd}.
The decoder here uses the other columns to select specific
groups of rows separately for each column, then votes using
those groups. The sparsity hypothesis is a restriction on the
target, and the method uses the given channel parameters.

\section{Completion after whole-line loss}\label{sec:lines}

Fix $H\in\Hn$. For sets $R,C$ of lost row and column labels,
the data are the rectangle on the two complements. Write
\[
 H=\begin{pmatrix} A&X\\ B&D\end{pmatrix},
\]
where $A$ is visible and $D=H[R,C]$. A completion is a matrix
in $\Hn$ agreeing on $A$. Here we identify completions under
signed permutations within $R$ and within $C$. The same actions
apply to the corner: if the missing row and column transforms
are $U,V$, the new corner is $UDV\tr$. All visible labels and
signs stay fixed. With fully labelled equality a single lost
row would already admit two completions by row negation.

For a set $Q$ of four distinct rows let
$T_Q=n^{-1}\sum_j\prod_{i\in Q}H_{ij}$. Call $Q$ closed if
the product is constant, equivalently $|T_Q|=1$. Use the transposed
definition for columns. The graph $G(H,R,C)$ has as vertices
the closed quadruples wholly contained in $R$ or wholly contained
in $C$, on their respective sides. A row vertex $Q$ and a
column vertex $P$ are adjacent exactly when $H[Q,P]$ is Hadamard.
It is the same coefficient $T_Q$ that appears in the row product
decoder. The graph uses the original square.

\subsection{From sign lines to completion classes}

The two Grams of $A$ determine $B\tr B=nI-A\tr A$ and
$XX\tr=nI-AA\tr$, so $A$ fixes the two border spans. If $rc<n$,
where $r=|R|$, $c=|C|$, the rows of $B$ and the columns of $X$
are independent. For example the full Gram of the $r$ rows is
$nI$, and deleting $c$ columns subtracts a sum of $c$ matrices
of rank one each with norm $r$. The same estimate applies to
columns. A second border $B'$ therefore has the form $UB$ for
an orthogonal $U$. Indeed $(B')\tr B'=B\tr B$, and if $BL=I$
then $U=B'L$ satisfies $U\tr U=I$ and $U\tr B'=B$. Similarly
$X'=XV\tr$. Orthogonality of the whole square gives
$A(B')\tr+X'(D')\tr=0$, which determines $D'$ uniquely from
the borders since $X'$ has full column rank. In particular
$D'=UDV\tr$. These identities also cover zero-size borders.
For a real combination giving a sign line in a border, full rank
and rational elimination give rational coefficients.

A sign line of a border is a pair of opposite sign vectors
in its span. On the row side consider the following property of
the coefficients, in the basis of the rows of $B$. A coefficient
vector gives a sign vector if and only if it is a signed coordinate
vector or is supported on a lost closed $Q$, has coefficients
$\pm1/2$ there, and the product of those four coefficient signs
is $-T_Q$. Use the same property on the column side. We call
this the sign line description.

\begin{theorem}[Lean]\label{th:graphdet}
Suppose $H\in\Hn$, $rc<n$, the sign line description holds on
both borders, and the lost closed quadruples on each side are
pairwise disjoint. For every choice of a reference column and a
reference row of $H$, the independent sets of $G(H,R,C)$
give Hadamard representatives agreeing on $A$. Each completion
is equivalent to precisely one of these choices.
\end{theorem}

\begin{proof}
On a lost closed $Q$ there are eight coefficient vectors of
signed halves of the stipulated parity, giving four lines.
Distinct lines are orthogonal, since two representatives
differ in two signs. Each half line has nonzero inner product
with every coordinate line in its block. An orthonormal basis
of sign lines therefore chooses all four coordinate lines or
all four half lines on each $Q$, and uses the coordinate lines
elsewhere. Up to signs and ordering it is specified by a
selection of blocks, separately on each border.

For the row basis change on $Q$ use the reflection
$I-uu\tr/2$ with $u$ the four signs of the chosen reference
column. The reflection is orthogonal and the signs of twice
each row of it have product $-T_Q$. For each column, its
four signs either equal $\pm u$ or are perpendicular to $u$,
because they have the same parity as $u$. Thus the reflection
negates the field of columns with pattern $\pm u$. This is
the closed-quadruple switch of Orrick
\cite[Section~3.2, Proposition~3.2]{O}. Apply the corresponding
rule with the chosen reference row to column blocks.

It remains to test the corner where two reflections act.
For a selected pair $Q,P$, normalize the columns of
$H[Q,P]$ to start positive. Their patterns are
$(1,a,b,\sigma ab)\tr$, where $a,b\in\{-1,1\}$ and
$\sigma=T_Q$. All normalized row products are positive
because each original row product on $P$ was the same.
Thus both the count with $a=-1$ and the count with $b=-1$
are even. Together with total count four, this forces the
four pattern counts to have the same parity. The odd case
is one of each and is exactly the case of a Hadamard corner.
The row reflection flips one pattern class, so it reverses
row parity precisely in that case. The column reflection
uses a vector $v$ of the original row parity. A sign row
of that parity has dot product with $v$ equal to zero or
$\pm4$, and stays a sign row after reflection. A sign row
of opposite parity has dot product $\pm2$, so its reflected
entries are even integers. The two reflections are therefore
compatible precisely on nonedges. Each selected pair of
blocks tests a disjoint submatrix. All other cells retain
their signs because at most one reflection acts on them.

The resulting signed matrices satisfy both Gram identities.
The border and corner formulas show that two choices are
equivalent exactly when their respective coefficient bases
agree up to signs and order. The basis decomposition gives
a unique choice for each completion class.
\end{proof}

In particular $z$ vertices on one axis alone give $2^z$ classes,
and one edge on two vertices gives three. The empty selection
represents the original square.

\subsection{The critical deletion scale}

Choose $R$ and $C$ independently and uniformly among sets of
sizes $r,c$. Write $x=n^{1/4}$, a real fourth root. For $K\ge0$
define the constants used in the finite bounds by
\[
\begin{split}
 D_K&=2K^5+3K^6+4K^7+12K^8+\bigl(K(1+K^2)\bigr)^2,\\
 S_K&=4K^4+2560000000(K+1)D_K+96(K^7+K^6+K^5)+4K^5,\\
 A_K&=K^2+4K^7+13K^4 .
\end{split}
\]

\begin{theorem}[Lean]\label{th:graphprob}
Let $H\in\Hn$, let $r,c$ be nonnegative integers, and take
real $x,K$ with $n=x^4$, $K\ge0$, $x\ge12$, $x\ge K+1$ and
$r,c\le Kx$. The probability that the graph representatives
fail to give the completion list as in Theorem~\ref{th:graphdet}
for every pair of reference labels is at most $2S_K/\sqrt x$.
Consequently the probability of failure tends to zero along any
sequence of fixed targets with $x\to\infty$ and $r,c\le Kx$
eventually for one fixed $K\ge0$.
\end{theorem}

In the finite statement the representatives are formed by the
following rule, which agrees with simultaneous disjoint reflections
under the hypotheses of Theorem~\ref{th:graphdet}. For a selected
family on the row side, use the row of the reflection belonging
to the selected block containing that row, or use the coordinate
row if there is no such block. If several selected blocks contain
it, fix one of them as a function of the selected family and row
label. Apply this rule to the column side and transform $H$ by
the two resulting matrices. The proof bounds the probability
of any overlap among lost closed quadruples as part of the
probability that the sufficient conditions fail.

\begin{proof}
The following argument is on the row side. Let $u_{\{i,j\}}=
H_iH_j/\sqrt n$ for each unordered pair. For any fixed $i$ the
$n-1$ vectors through $i$ form an orthonormal basis of the
space perpendicular to the constants. Summing these basis
projections shows that the full pair Gram $G$ satisfies
$G^2=(n/2)G$. Thus $W=G-I$ has zero diagonal, vanishes
between different pairs sharing a label, and has entry $T_{P\cup Q}$
for disjoint pairs $P,Q$. Its squared row sums are $n/2-1$,
and the sum of squares in a row over all pairs through any fixed
label is at most one by the basis projection.

Let $W_R$ restrict $W$ to pairs in $R$. Set $p_R=r/n$.
A prescribed set of $j$ labels is included with probability
$(r)_j/(n)_j\le p_R^j$, where $(u)_j$ is the falling factorial.
Define
\[
 D_R=\sum_P\ \sum_{Q\ne L}(W_R)_{PQ}^2(W_R)_{PL}^2 ,
\]
with all pair labels in $R$. If $Q,L$ overlap, sum first
over $L$ using the two shared-label basis bounds, then sample
the five distinct labels of a nonzero term. If they are disjoint
there are six labels
and the squared row-sum bound applies. This gives
$\E D_R\le n^3p_R^5+n^4p_R^6$. In each row, if $s_0$ is the
sum of squared entries and $m_0$ their maximum, the ordered
cross terms total at least $(s_0-m_0)^2$. Thus the excess of
a row's squared sum over its largest squared entry is bounded
by $\sqrt{D_R}$.

For the off-diagonal squared Frobenius norm of $W_R^2$, expand
as a sum over cycles $P,Q,P',Q'$ of four pairs with $P\ne P'$.
The terms with $Q=Q'$ are accounted for by $D_R$.
For $Q\ne Q'$ classify by $|P\cap P'|$ and $|Q\cap Q'|$,
each zero or one. With two shared labels, fixing these labels
gives the fourth-power trace sum of the change of basis between
two pair bases after dropping their common vector. Its
unrestricted sum is $n-2$, and the removal of equal indices
costs $O(n)$ for each fixed pair of shared labels, so the
signed sum is $O(n^3)$. With one shared label, the unrestricted
sum over $Q,Q'$ vanishes by
$W^2=(n/2-2)W+(n/2-1)I$. Removing the terms with the other
overlaps again leaves a signed sum of size $O(n^3)$.
With neither overlap the full trace $\operatorname{tr}(W^4)$
is $O(n^5)$ by the pair Gram identity, and the repeated-pair
terms cost $O(n^4)$. Within each class the inclusion probability
is the same for every term, so the signed sums can be used
before bounding the expectations. The finite estimates give
\[
 \E\|\operatorname{offdiag}(W_R^2)\|_F^2
 \le n^3p_R^5+n^4p_R^6+n^3p_R^6+4n^3p_R^7+12n^5p_R^8 .
\]

Call a four-set exceptional when $|T_Q|>1/2$. For any triple,
Parseval gives at most four exceptional fourth partners.
Consequently the expected number $J_R$ of exceptional
quadruples in $R$ is at most $4n^3p_R^4$. The expected number
of ordered overlapping distinct pairs is bounded by
$96(n^5p_R^7+n^4p_R^6+n^3p_R^5)$: for an overlap of size
$j=1,2,3$, choose the first quadruple, the shared labels,
and $3-j$ further labels, then use bounded triple codegree.
For each sampled exceptional nonclosed quadruple, fix a
minority-parity column before drawing $C$. The probability of
losing any of those witnesses is at most
$4n^3p_R^4 c/n$, by independence of $C$ and the first moment.

To see why these estimates control sign lines, adjoin the
normalized constant vector to the pair products. Its Gram
is $\operatorname{diag}(1,I+W_R)$ before column loss.
Deleting the columns in $C$ subtracts a positive semidefinite
matrix of operator norm at most $\delta=c(1+\binom r2)/n$,
by summing the norms of the deleted outer products.
If $z$ is a coefficient vector of a sign row of $B$, square
the row entrywise. Then
\[
 g=(\|z\|^2-1)/2,\qquad b_{\{i,j\}}=z_i z_j
\]
give a kernel vector $(g,b)$ of the restricted Gram.

Let $\mathcal V$ be the pairs outside the exceptional
quadruples. Every entry in the corresponding rows of $W_R$
has magnitude at most $1/2$. If $D_R\le d^2$ and
$\|\operatorname{offdiag}(W_R^2)\|_F^2\le f^2$ with $d,f\ge0$,
the compression of $W_R^2$ to $\mathcal V$ is bounded above
in operator norm by $1/4+d+f$. The square of the compression
of $W_R$ is dominated by that compression of $W_R^2$.
Thus the $\mathcal V$ Gram block is bounded below by $1-t$
when $t\ge0$ and $1/4+d+f\le t^2$. At $t=3/4$ the constant
and $\mathcal V$ equations give
$|g|+\|b_{\mathcal V}\|\le(4k+10e)\|b\|$ when the coupling
between exceptional and remaining pairs has Frobenius norm
at most $k$, and the erasure perturbation has operator norm
at most $e$ with $0\le e\le1/2$.

For the uniform numerical bounds put
$\mathcal D_R=D_R+\|\operatorname{offdiag}(W_R^2)\|_F^2+\delta^2$.
The expectation bounds give $\E\mathcal D_R\le D_K/x^2$.
The finite residual argument uses the event
\[
 1280000000\,\mathcal D_R(r+1)(J_R+1)\le1.
\]
A row of $W_R$ with an entry exceeding $1/2$ in magnitude has
its remaining squared mass bounded by its contribution to $4D_R$.
The constant and pair equations bound the norm of
$(g,(I+W_R)b)$ by $\delta\|(g,b)\|\le2\delta\|b\|$.
For a large pair entry, dropping all products except the one
with its partner costs at most $2\sqrt{D_R}\|b\|$ in
that row equation. The coupling from exceptional pairs to
$\mathcal V$ has norm at most $2\sqrt{D_R}$ by summing the
squared mass bounds. The inverse Gram on $\mathcal V$ has norm
at most four on the stated event.

Put $\eta=128\mathcal D_R$. Each squared residual of a
large pair with its partner, the squared norm error
$(\|z\|^2-1)^2$ and the small-pair energy $\|b_{\mathcal V}\|^2$
are at most $\eta\|b\|^2$. The case $b=0$ gives an original
coordinate line. Otherwise write $M\ge m>0$ for the two largest
coefficient magnitudes. The exceptional pairs contribute at
most $6J_R(Mm)^2$ to $\|b\|^2$, so
$\|b\|^2\le12(J_R+1)(Mm)^2$ since $\eta\le1/2$. Thus
$\eta(r+1)\|b\|^2\le (Mm)^2/100000$. The largest product $Mm$
must occur in an exceptional block $Q$ because its square
exceeds the small-pair energy. Number that block with the two
largest magnitudes first. The pair and norm residual bounds
give the pair and norm inequalities below. Pairing the largest
coefficient with each outside label uses pairs in $\mathcal V$.
This bounds the squared tail by $\eta\|b\|^2/M^2$, and
Cauchy-Schwarz bounds the absolute tail by
$m/\sqrt{100000}\le1/8$, since the norm bound gives $m\le M\le2$.
\[
 \begin{split}
 |z_1z_2+T_Q z_3z_4|&\le Mm/32,\\
 \sum_{i\notin Q}z_i^2&\le M^2/32,\qquad
 |\|z\|^2-1|\le M^2/32,\qquad
 \sum_{i\notin Q}|z_i|\le1/8 .
 \end{split}
\]
The pair inequality and $|T_Q|\le1$ force each magnitude on
$Q$ to be at least $31M/32$. The norm bounds then put all four
in $[7/16,9/16]$, and the product of their signs is opposite
to $\operatorname{sgn} T_Q$. Round to signed halves on $Q$
and zero elsewhere. Every surviving coordinate changes by
at most $4/16+1/8=3/8$. For a nonclosed $Q$ with a surviving
minority column, the rounded sum on that column is even,
which contradicts its distance from the original sign.
On a closed $Q$ the rounded sum is a sign in every column,
since the parity is odd. It must equal the original sign
on surviving columns. Full rank forces equality of coefficients.
Conversely these signed halves give sign rows. This proves the
sign line description simultaneously for every possible
coefficient vector under the stated event conditions.

For the chance of violating the numerical condition, split
at $J_R=\sqrt x$ and use Markov on each term. Since
$\E J_R\le4K^4$ and $r+1\le(K+1)x$, the failure probability
is at most
$[4K^4+2560000000(K+1)D_K]/\sqrt x$.
Adding the overlap and minority-column bounds costs at most
$[96(K^7+K^6+K^5)+4K^5]/x$. Thus the sign line description and
disjointness hold on this axis except with probability at most
$S_K/\sqrt x$. The same estimate on the other axis and the
union bound give the theorem by Theorem~\ref{th:graphdet},
since the stated size hypotheses imply $rc<n$.
\end{proof}

Schur independence of the original sign lines would make the
constant and pair products independent. Kueng and Tropp
\cite[Definition~2.1 and Theorem~I]{KT} use that condition for
polynomial sign decomposition. Here the kernel can be nontrivial
on the exceptional blocks. The argument controls those
dependencies and classifies the extra sign lines.

\subsection{Uniqueness and closed-quadruple counts}

Let $Q_r,Q_c$ be the numbers of closed quadruples on the two
axes of $H$ and set
\[
 \mu_r=Q_r\frac{(r)_4}{(n)_4},\qquad
 \mu_c=Q_c\frac{(c)_4}{(n)_4}.
\]
A falling factorial of a nonnegative integer smaller than its
length is zero. Let $\mathcal U$ be the event of a unique
completion class and let $\mathcal A$ be the event of at least
one lost closed quadruple on either axis.

\begin{theorem}[Lean]\label{th:unique}
Under the finite hypotheses of Theorem~\ref{th:graphprob},
\[
 \Pr(\mathcal U^c\mathbin{\triangle}\mathcal A)
   \le 2S_K/\sqrt x,\qquad
 \left|\Pr(\mathcal U)-e^{-\mu_r-\mu_c}\right|
   \le 2S_K/\sqrt x+2A_K/x .
\]
Along sequences with $x\to\infty$, $n=x^4$ and $r,c\le Kx$
eventually for one fixed $K\ge0$, both errors tend to zero.
\end{theorem}

\begin{proof}
A graph has only one independent set if and only if it has
no vertices. The graph result therefore gives the first
inequality.

For the second, consider a family of $Q$ closed quadruples on
one axis. Each triple has at most one closed fourth partner:
the product of the three lines determines the fourth up to
sign, and distinct rows are orthogonal. Thus
$24Q\le(n)_3$. For a fixed size $r$, first draw $r$ labels
independently with replacement. Each four-set of positions has
hit probability $q=24Q/n^4\le1/n$. When testing avoidance of
one more hit, remove from the avoidance condition all earlier
events whose positions intersect it. The remaining condition
is independent of the new hit. Restoring the removed events
costs at most the sum of their joint hit probabilities and
the sum of the products of their marginal probabilities.
Given a hit on four positions, an intersecting different
four-set of positions has hit probability at most $1/n$,
since at least one fresh label remains and three distinct
labels determine at most one fourth. There are at most
$4\binom{r-1}{3}$ intersecting events for each test, so the
avoidance recurrence differs from successive multiplication
by $1-q$ by at most $4r^3/n^2$ per test. The product of
$\binom r4$ factors differs from
$\exp(-Q(r)_4/n^4)$ by at most $\binom r4 q^2$.

Conditioning on distinct labels gives the uniform $r$-set,
at a cost bounded by the collision probability, at most $r^2/n$.
For $n\ge12$ the change of exponential mean from
$Q(r)_4/n^4$ to $Q(r)_4/(n)_4$ costs at most $12r^4/n^2$,
by the falling factorial expansion and $Q\le n^3$.
Altogether the error for one side is at most
\[
 \frac{r^2}{n}+\binom r4\frac{4r^3+1}{n^2}
       +\frac{12r^4}{n^2}\le A_K/x
 \quad (n=x^4,\ r\le Kx,\ x\ge1).
\]
The row and column avoidance events are independent. Their
product approximates $e^{-\mu_r-\mu_c}$ with error at most
$2A_K/x$. The first inequality transfers this to $\Pr(\mathcal U)$.
\end{proof}

In particular, if both closed-set counts are $o(n^3)$, then
$\Pr(\mathcal U)\to1$ throughout the fourth-root range.
At $r,c=o(n^{1/4})$, the same conclusion holds without
that restriction because $Q_r,Q_c=O(n^3)$.

The distinction between a fixed size draw and independent
deletion matters for the count law. The next bound is for
independent loss of lines on one axis.

\begin{proposition}[Lean]\label{pr:bern}
Let $H\in\Hn$. Independently delete each row with probability
$0\le p\le1$, and let $Z_c$ count the closed row quadruples
entirely deleted, with $Q$ closed quadruples before deletion.
For any $J\subseteq\mathbb N$,
\[
 \left|\Pr(Z_c\in J)-\operatorname{Poisson}(Qp^4)(J)\right|
 \le Q(32n^2p^7+48np^6+32n^2p^8+p^8).
\]
If $n=x^4$, $x\ge1$ and $p\le K/x^3$ for a real $K$, the
bound can be replaced by $(32K^7+48K^6+33K^8)/x$.
\end{proposition}

\begin{proof}
Expose the hit indicators of the quadruples in any fixed order.
When adding a quadruple, temporarily remove the earlier indicators
with intersecting labels. The sum left is independent of the new
hit. For any count event the cost of replacing the joint probability
of the old sum and the new hit by the product of marginals is
bounded by the sum of joint hits on the removed indicators plus
$p^4$ times their marginal hit probabilities. There are at
most $16n^2$ intersecting earlier quadruples, at most $24n$
of them with a two-label intersection, and none with a three-label
intersection. Thus a bound for the product replacement error is
$16n^2p^7+24np^6+16n^2p^8$. The recurrence for a count event
and its unit shift uses this error twice. An independent Poisson
increment of mean $p^4$ has masses $e^{-p^4},p^4e^{-p^4}$
at zero and one. Comparing these with a Bernoulli increment in
the upper inequality costs at most $p^8$, using
$1-p^4\le e^{-p^4}$. The same upper inequality for the
complement of the event bounds the error below. Telescoping
over all $Q$ steps gives the first bound. Use $Q\le n^3$ and
$p\le K/x^3$ to obtain the second.
\end{proof}

\subsection{The Walsh graph law}

In a Walsh matrix the four labels of a closed quadruple sum
to zero, by nondegeneracy of the binary dot product. Thus the
quadruples are affine binary planes and each triple has one
fourth partner. On both axes $Q_r=Q_c=(n)_3/24$. If
$r/n^{1/4}\to u$ and $c/n^{1/4}\to v$, Theorem~\ref{th:unique}
gives the uniqueness limit $\exp(-(u^4+v^4)/24)$.
The full graph law specifies the dependence between simultaneous
row and column choices.

Order the lost row planes and the lost column planes independently
and uniformly within each family. Let a fixed $a\times b$ binary
matrix $F$ with $m$ ones represent an ordered incidence pattern.
The restricted mass of $F$ is the probability of that pattern,
with these two side sizes and with pairwise disjoint planes on
each side. An outcome with overlap contributes zero.

\begin{theorem}[Lean]\label{th:walshrestricted}
Consider Walsh squares on $\F^{d_k}\times\F^{e_k}$ with
$n_k=2^{d_k+e_k}=x_k^4$ for each $k$ and real $x_k\to\infty$.
Let $r_k,c_k$ be the fixed deletion sizes on the two axes.
If $r_k/x_k\to u$ and $c_k/x_k\to v$, the restricted mass
of every fixed $a\times b$ incidence pattern $F$ tends to
\[
 e^{-\alpha-\beta}\frac{\alpha^a}{a!}\frac{\beta^b}{b!}
       (3/8)^m(5/8)^{ab-m},\qquad
 \alpha=u^4/24,\quad\beta=v^4/24.
\]
The probability of overlap among distinct lost planes on either
axis tends to zero.
\end{theorem}

\begin{proof}
The overlap estimate in the proof of Theorem~\ref{th:graphprob}
applies to closed planes. For the mass on disjoint families,
fix the row size $r$ and suppose $r\ge4a$. Draw $a$ independent
uniform triples $(t_i,x_i,y_i)$ of binary vectors and an
independent uniform $(r-4a)$-set of remaining labels.
Use the slots $t_i,t_i+x_i,t_i+y_i,t_i+x_i+y_i$ for plane $i$.
Require distinct slots avoiding the remainder and exactly the
specified planes in the combined set. Make the independent
construction on the column side with $c,b$. Require the desired
pattern $F$. Each row family in the original draw has a unique
remainder and $24^a$ descriptions by triples. The probability
for the original draw with uniform ordering is therefore the
probability in this construction multiplied on the row side by
\[
 \frac{n^{3a}\binom n{r-4a}}{24^a a!\binom nr}
 =\frac{n^{3a}(r)_{4a}}{24^a a!(n-r+4a)_{4a}},
\]
and by the analogous column factor. If the side has too few
slots the restricted mass is zero. In that case a positive
requested plane count has limiting factor zero along such a
subsequence. In the other cases the two factors tend to
$\alpha^a/a!$ and $\beta^b/b!$ by the falling factorials.

With the remainder fixed, a collision involving a slot has
probability $1/n$. Any additional putative plane involving
a slot and different from a prescribed group of four has
zero sum with probability $1/n$: some nonempty proper subset
of a triple's four slots occurs in it, so its sum is a nonzero
linear form of that triple's independent vector variables.
There are $O_a((r+1)^3)$ tests involving slots, so their
total error is $o(1)$, and likewise on the column side.
It suffices to test avoidance in the two remainder sets
and the desired pattern on the independently sampled directions.
The remainder avoids lost planes with product probability
$e^{-\alpha-\beta}+o(1)$ by the avoidance estimate above.

Translating each plane to the origin changes only row or
column signs of the corner. The corner is Hadamard exactly
when the $2\times2$ matrix pairing the two row directions
with the two column directions is nonsingular over $\F$.
In the singular case two rows on the direction space are
equal, and in the nonsingular case the rows are all four
characters. With probability $1-O_a(1/n)$ the $2a$ row
direction draws are linearly independent. Then the pairing
map on each column direction is onto $\F^{2a}$ with equal
fibres. For the $2b$ independent column directions the
$4ab$ bits are independent fair bits. Each of the $ab$
separate binary matrices is invertible with probability
$6/16=3/8$. Multiplication gives the prescribed mark mass
and the claimed limit.
\end{proof}

\begin{corollary}[Paper proof]\label{co:walshgraph}
Under the hypotheses of Theorem~\ref{th:walshrestricted}, the
full ordered graph converges in total variation to the graph
with independent Poisson side sizes of means $\alpha,\beta$,
and independent edges of probability $3/8$ conditional on
the sizes. The number of completion classes converges in
distribution to the number of independent sets in this graph.
\end{corollary}

\begin{proof}
The unrestricted ordered masses differ from the restricted
ones by at most the probability of overlap, which tends to
zero. The limiting masses sum to one. On this countable
space, truncate to a finite set of patterns of arbitrarily
large limiting mass, and apply convergence on that set.
This gives total variation convergence. Take the independent-set
count and use Theorem~\ref{th:graphprob} to pass to the
completion classes, with probability of discrepancy tending
to zero.
\end{proof}

\section{Open questions}

\begin{itemize}
\item At Hadamard orders $n\equiv4\pmod8$, can $U(n)$ have
positive density, even along orders of the form $4p$ for an odd
prime $p$? Can a deterministic polynomial-time algorithm produce
a universally safe mask with the proved order of hidden area?

\item For fixed $0<\delta<1/2$, is the largest list at radius
$(1-\delta)n$ polynomial in $n$? The Walsh rectangles in
Proposition~\ref{pr:graphtrades} all contain $(0,0)$. Reversing
that entry in the centre puts their neighbours at distance
$n-1$, so at that radius a quasipolynomial list is possible.
How many clean fresh observations suffice for worst case
estimation if unique consistency is unnecessary?

\item Can a polynomial-time decoder for an arbitrary fixed target
use a vanishing observation density without a damaged copy?
Kline asks this for random erasures
\cite[Scope and open problems]{Kd}.

\item Can closed quadruples give a polynomial decoder for the
noisy cell channel even when the row product tail bound is too
large? For a closed $Q=\{i,a,b,k\}$ the sign identity is
$H_{ij}=T_QH_{aj}H_{bj}H_{kj}$, so
$T_Q Z_{aj}Z_{bj}Z_{kj}/(p\rho)^3$ is one unbiased vote.
Suppose $n\ge4$, every nonclosed quadruple has $|T_Q|\le1/2$,
and each $i$ belongs to at least $L$ closed quadruples whose
triples of other labels are pairwise disjoint. Can one estimate
and use such votes to obtain failure probability at most
$3/n^2$ whenever $np^4\rho^8\ge65536\log n$ and
$Lp^3\rho^6\ge4096\log n$?

\item Can one find the completion list in polynomial bit time
from the visible rectangle alone, with a declared failure
outcome of probability $o(1)$ at the fourth-root scale?
The Gram gives the two border spaces. Enumerating sign
assignments on pivots in both spaces gives a finite search.
The graph classification describes the list relative to a
known target. When both closed-set counts are $o(n^3)$,
what controls the first larger scale with appreciable ambiguity?

\item Which Hadamard matrices are nearest to the matching Gram
error family in Farrell \cite[Theorem~1.3]{N}, and how many are
there?
\end{itemize}

\appendix
\section{Lean verification}\label{sec:lean}

The source is at \href{\projecturl}{commit
\texttt{\leancommit}} of \texttt{paf0186/math}.
Each audit path below is relative to its project in
\path{hadamard/repair-library}. The toolchain is Lean
\texttt{4.38.0-rc2}, with Mathlib at
\texttt{3b556f815b813d7d43e156c4ffc2c07abb413ce0}.
The masks use Mathlib's real Hadamard predicate. The other
three projects use rational signs and rational Gram equations,
which give the same sign squares over the reals. Their
probability bounds are real. Where the real border span is
used, full-rank rational elimination gives rational coefficients
for each sign vector.

From each project directory in a full checkout, source
\path{../../../tools/lean-env.sh}, run
\verb|lake exe cache get| and \verb|lake build|,
then run \verb|lake env lean -j2| on each audit file.
The audits of the four identification projects give 554 axiom
reports. The only axioms appearing are \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
The tables map the numbered statements to their declarations.
Rows marked Paper proof give audited ingredients where applicable.

\newcommand{\dec}[1]{\nolinkurl{#1}}
\newcolumntype{Y}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\ma}[1]{\href{\proofurl/masks/#1}{\nolinkurl{#1}}}
\newcommand{\laudit}[1]{\href{\proofurl/list-repair/#1}{\nolinkurl{#1}}}
\newcommand{\raudit}[1]{\href{\proofurl/row-products/#1}{\nolinkurl{#1}}}
\newcommand{\waudit}[1]{\href{\proofurl/whole-lines/#1}{\nolinkurl{#1}}}

\subsection{Fixed observation masks}
The declarations are in namespace \dec{Masks}.

\begin{longtable}{@{}Y{.09\linewidth}Y{.55\linewidth}Y{.29\linewidth}@{}}
\toprule
Result & Lean declaration or ingredient & Audit in \dec{masks}\\
\midrule
\endhead
\ref{th:mask} &
 \dec{U_lower}, \dec{U_le_Umin}, \dec{fixed_masks} &
 \ma{Audit.lean}\\
\ref{lem:basis} & \dec{fixed_bases} & \ma{Audit.lean}\\
\ref{pr:diffcount} & \dec{difference_count} & \ma{Audit.lean}\\
\ref{pr:halfsquare} & \dec{fixed_square} & \ma{Audit.lean}\\
\ref{lem:embed} & \dec{block_trade_of_hadamard} & \ma{EmbedAudit.lean}\\
\ref{th:factor} & Paper proof. \dec{block_trade_of_hadamard},
 \dec{exists_commonRows}, \dec{pack_blocks_of_density}
 are ingredients. &
 \ma{EmbedAudit.lean}, \ma{PackAudit.lean}\\
\ref{th:mask4} & Paper proof. The trade classification is
 \dec{Switch.classify} in the deposited minimum trades project. &
 \href{https://github.com/paf0186/math/blob/\leancommit/submitted-lean/minimum-trades/Audit.lean}{\nolinkurl{minimum-trades/Audit.lean}}.\\
\ref{pr:finitevis} & \dec{exists_finite_visible_mask} &
 \ma{DistanceAudit.lean}\\
\ref{th:visible} & \dec{exists_visible_distance} &
 \ma{DistanceAudit.lean}\\
\ref{pr:visunique} & \dec{unique_of_visible_distance} &
 \ma{DistanceAudit.lean}\\
\bottomrule
\end{longtable}

The dyadic upper bound uses \dec{band_bound},
\dec{dyadic_packing} and \dec{upper_of_packing} in
\ma{Audit.lean}. The distinct sample bound
\dec{exists_commonRows} requires $b\le qR/2$. The finite
visible-distance proof uses \dec{visible_confinement}, which
gives at most $s$ affected labels on each axis, and
\dec{smallSupports_le_pow} for the padded-support count.
Both are in \ma{DistanceAudit.lean}.

\subsection{Listing and fresh observations}
The declarations are in \dec{ListRepair}, with fresh sampling
in \dec{ListRepair.Fresh}.

\begin{longtable}{@{}Y{.09\linewidth}Y{.55\linewidth}Y{.29\linewidth}@{}}
\toprule
Result & Lean declaration or ingredient & Audit in \dec{list-repair}\\
\midrule
\endhead
\ref{th:listcount} & \dec{exhaustive_repairList_growth} &
 \laudit{NestedAudit.lean}\\
\ref{th:listsearch} & Paper proof. \dec{exists_preserving_record},
 \dec{repairRecord_card_bound}, \dec{mem_repairList_iff},
 \dec{erasedProblem_nested}, \dec{nested_completion_card_le} &
 \laudit{Audit.lean}, \laudit{NestedAudit.lean}\\
\ref{pr:nested} &
 \dec{nested_completion_card_le}, \dec{Nested.exists_pivotCoordinates},
 \dec{Nested.differenceSpace_dim_drop} &
 \laudit{NestedAudit.lean}\\
\ref{pr:graphtrades} & \dec{walsh_list_lower},
 \dec{graphTrade_diff}, \dec{graphTrade_hadamard},
 \dec{graphTrade_distance}, \dec{graphTrade_injective} &
 \laudit{WalshAudit.lean}\\
\ref{th:fresh} & \dec{Fresh.exhaustive_fresh_failure_le_inv_sq},
 \dec{Fresh.pair_tie_or_beat_le} &
 \laudit{FreshUpperAudit.lean}\\
\ref{th:freshnoisy} & \dec{Fresh.walsh_average_success_le},
 \dec{Fresh.walsh_success_bound_tendsto_zero} &
 \laudit{FreshLowerAudit.lean}\\
\ref{th:freshclean} & \dec{graphTrade_inter_card},
 \dec{clean_miss_tendsto_zero}, \dec{clean_miss_tendsto_one} &
 \laudit{CleanAudit.lean}\\
\bottomrule
\end{longtable}

The exact cubic-only list with its true load test is
\dec{cubicList_iff} in \laudit{TailAudit.lean}.
The passing-witness statement \dec{exists_passing_row_draws}
in \laudit{Audit.lean} includes the true score threshold and
the load floor. \laudit{ArithmeticAudit.lean} checks the
rational record comparisons and operand bounds. The separate
machine declarations \dec{listing_at_cutoff} and
\dec{listing_quasipolynomial} take the named
\dec{PrescribedErasureListing} premise for an encoded general
solver. The paper's bit-cost proof uses the nested search.
The formal size and membership theorem uses the exhaustive
finite solver.

\subsection{Row product recovery}
The declarations are in namespace \dec{RowProducts}. The schedule
bound is defined in \dec{RowProducts/Work.lean}.

\begin{longtable}{@{}Y{.09\linewidth}Y{.55\linewidth}Y{.29\linewidth}@{}}
\toprule
Result & Lean declaration or ingredient & Audit in \dec{row-products}\\
\midrule
\endhead
\ref{th:products} & \dec{recovery_failure_bound},
 \dec{recovery_success_bound} & \raudit{Audit.lean}\\
\ref{pr:rowwork} & \dec{decoder_work_le},
 \dec{integer_decode_eq}, \dec{integer_recovery_bound} &
 \raudit{WorkAudit.lean}\\
\bottomrule
\end{longtable}

The estimates, weights and moments are real. The $\le1/(16s)$
accuracy event is for estimates formed without the target column.
\dec{greedy_pack_properties} gives the disjointness and coverage
of the deterministic greedy selection, and the moment and
majority results apply to that selection in the fixed label
order. The counted schedule charges indexed reads and threshold
tests as operations. The rational comparison, vote and operand
bounds are in \raudit{WorkAudit.lean}. Bit complexity also uses
the implementation argument in Section~\ref{sec:products}.
The Walsh and switch examples are checked in
\raudit{ExamplesAudit.lean}.

\subsection{Whole-line loss}
The declarations are in \dec{WholeLines}. The Bernoulli count
bound uses \dec{WholeLines.Bernoulli}. The symbols $S_K,A_K$
in Section~\ref{sec:lines} are respectively \dec{spanConstant}\,$K$
and \dec{Draw.rateConst}\,$K$.

\begin{longtable}{@{}Y{.09\linewidth}Y{.55\linewidth}Y{.29\linewidth}@{}}
\toprule
Result & Lean declaration or ingredient & Audit in \dec{whole-lines}\\
\midrule
\endhead
\ref{th:graphdet} & \dec{graph_completion_list},
 \dec{graph_completion_classes}, \dec{graphRepresentative_completion}
 & \waudit{GraphListAudit.lean}\\
\ref{th:graphprob} & \dec{finite_graph_completion_law},
 \dec{graph_completion_law}, \dec{sign_line_classification_rate}
 & \waudit{GraphListAudit.lean}, \waudit{SignLinesAudit.lean}\\
\ref{th:unique} & \dec{finite_completion_law}, \dec{completion_law},
 \dec{Draw.exact_avoidance}
 & \waudit{CriticalAudit.lean}, \waudit{AvoidAudit.lean}\\
\ref{pr:bern} & \dec{Bernoulli.closed_poisson},
 \dec{Bernoulli.closed_poisson_rate} & \waudit{PoissonAudit.lean}\\
\ref{th:walshrestricted} & \dec{walsh_ordered_incidence_limit},
 \dec{walsh_graph_overlap_limit} & \waudit{WalshGraphLawAudit.lean}\\
\ref{co:walshgraph} & Paper proof. The incidence masses and overlap
 bound are those of Theorem~\ref{th:walshrestricted}. &
 \waudit{WalshGraphLawAudit.lean}\\
\bottomrule
\end{longtable}

The border calculation uses \dec{border_independent} in
\waudit{CompletionAudit.lean} and \dec{Oracle.basis_iff} in
\waudit{OracleAudit.lean}. The finite spectral and erasure
estimates are \dec{sampled_isolated_eigenvalue_lower_bound}
and \dec{sampled_kernel_residual} in \waudit{GramAudit.lean}.
Their hypotheses include the squared bounds on $D_R$ and on
the off-diagonal norm, and the kernel estimate requires
$0\le e\le1/2$. The numerical residual conditions and their
consequences are in \waudit{ResidualAudit.lean},
\waudit{RateAudit.lean} and \waudit{SignLinesAudit.lean}.
The row and column corner tests are in
\waudit{GraphCornerAudit.lean} and \waudit{GraphBasisCornerAudit.lean}.
The Walsh uniqueness limit and subcritical uniqueness are also
audited directly in \waudit{FrameAudit.lean}.

\subsection{Finite checks}

The repository also gives small computational checks. The repair
script uses known edits to test good records. The noisy row product
trials use the true support size, a supplied odd block count and
a positive vote at a zero median. Those trials are for a variant
of the rule in Theorem~\ref{th:products}. The whole-line script
uses both hidden borders and the corner of a known target to
enumerate completions by rational pivots. For example, on
McKay's order-12 representative, deleting rows $\{0,1,2,3\}$ and
columns $\{2,4,6,7\}$ gives two classes with no closed quadruple
deleted. On his three order-20 inputs, rows $\{0,1,2,3\}$ and
columns $\{0,9,14,15\}$ give the same count
\cite[orders~12 and~20]{McKay}. These finite checks illustrate
Hall-set switching \cite[Proposition~3.4]{O}. The input-specific
counts are computational, while the exhaustive full-rank
criterion is proved in \waudit{OracleAudit.lean}.


\begin{thebibliography}{10}
\bibitem{N}
P.~Farrell, Sign matrices with Gram error below $16n$ are within
two entries of a Hadamard matrix, \hexag{2612.11970v1}.
\end{thebibliography}
\end{document}